\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,booktabs,tabularx,tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[hidelinks]{hyperref}
\newcommand{\one}{\mathbf 1}
\newcommand{\R}{\mathbb R}

\DeclareMathOperator{\tr}{tr}
\title{Graphs of Graphs, Networks of Networks, and Transformation Spaces\\[4pt]\large A Survey by AI}
\author{Sándor Bozóki}
\date{Revised December 2026}
\begin{document}
\maketitle
\begin{abstract}
A spanning tree can be a vertex in a graph of alternative designs; a molecule can be a vertex in a network of interacting molecules. These constructions look alike but answer different questions. In the first, a path is an instruction for changing an object; in the second, it connects objects that coexist. A third usage concerns graphs on inferred groups of variables. This AI-written survey compares the three usages through their state spaces, equivalence relations and edge semantics. Examples range from matroid exchange and Whitehead moves to graph rewriting, network control and statistical design. Two finite examples expose information easily lost in a schematic diagram: the Whitehead graph on six-vertex cubic multigraphs and the failure of optimal comparison designs on four alternatives to form a nested sequence.
\end{abstract}
\tableofcontents
\section{General transformation-space formalism}
Fix a family $\Omega$ of objects and a binary relation $R$. The directed state graph has an arc $x\to y$ precisely when $xRy$. If $R$ is symmetric, one may use undirected edges. Taking the undirected shadow of a nonsymmetric relation is a different operation: it forgets which journeys can actually be made. A rule system supplies a useful refinement. Each admissible move instance $t$ at $x$ determines a target $t(x)$; distinct instances can have the same target, even $x$ itself. Keep these parallel arcs and loops for counting or sampling; suppress them when only adjacency of distinct states matters.

Three choices precede any distance calculation. What objects are feasible? When are two objects considered the same? What is one move? For example, a tree may have a fixed labelled vertex set, only labelled leaves, a fixed plane embedding, or no labels at all. Shortest-path distance counts moves only after those choices have been made. Unreachable targets have distance $+\infty$; directed distances need not be symmetric. A weight on a state measures its quality, whereas a cost on a move measures the effort required to reach its target.

\subsection{The ambient cube}
On $[n]=\{1,\ldots,n\}$ there are $N=\binom n2$ possible edges. Edge indicators identify the simple graphs with $\{0,1\}^N$. Toggling one edge gives the hypercube, with distance $|E(G)\mathbin\triangle E(H)|$. Orienting toggles from absence to presence gives the Hasse diagram of the Boolean lattice. Sampling a permutation of the $N$ edges gives a uniform maximal directed path. Its connected suffix begins at the \emph{actual first connected state}, not at a deterministic edge budget. Connectivity is preserved thereafter.

Restricting the vertices and changing the moves are different operations. The subgraph of the toggle cube induced by graphs with exactly $m$ edges has no edges. To travel within that layer one must introduce exchanges. Without additional feasibility constraints the resulting graph is a Johnson graph; fixed degrees require more restrictive exchanges still.

\subsection{Quotients and probability}
Suppose a finite group $\Gamma$ acts by state-graph automorphisms. Give its orbits an arc when some representatives are adjacent. Every quotient path lifts from any prescribed representative of its initial orbit: at each step transport a witnessing arc by a group element. For reversible unit moves the distance between orbits therefore equals $\min_{\gamma\in\Gamma}d(x,\gamma y)$. Neither the number of lifts nor their probabilities are recorded by simple adjacency. An arbitrary partition, unlike an orbit partition, need not even permit path lifting.

Let $P$ be a transition kernel satisfying $P(\gamma x,\gamma y)=P(x,y)$. Then
\[
 \bar P([x],[y])=\sum_{z\in[y]}P(x,z)
\]
is independent of the representative $x$ (strong lumpability). Any stationary law pushes forward by summing its mass over each orbit. For the simple random walk on a finite connected \emph{undirected} graph with at least one edge, the resulting mass is proportional to $|[x]|\deg(x)$. For a uniform labelled law it is proportional to $|[x]|$ alone; under vertex relabelling this is $n!/|\operatorname{Aut}(x)|$. There is no general degree formula for a directed chain. A uniform walk over distinct quotient neighbours is yet another experiment.

\section{Exchange graphs of spanning trees and matroid bases}
Fix a connected host $H$. Insert an edge outside a spanning tree $T$; the new edge closes exactly one cycle. Deleting any other edge of that cycle gives a neighbouring tree. This is an exchange, not the addition of one edge. To reach a target $U$, insert an edge of $U\setminus T$. Its fundamental cycle contains an edge outside $U$, since $U$ is acyclic. Delete that edge. Repetition reaches $U$ in exactly $|T\setminus U|$ exchanges; no move can reduce the discrepancy by more than one.

The basis exchange axiom gives the same distance $d(B,C)=|B\setminus C|$ for bases of a finite matroid. The exchange graph is an isometric subgraph of the corresponding Johnson graph. Maurer characterises basis graphs intrinsically \cite{r73}; Holzmann and Harary study the tree graph of a matroid \cite{r56}. Cummins' Hamilton circuits give cyclic listings by single exchanges in nontrivial spanning-tree graphs \cite{r29}. A Hamilton listing is not required for reverse search: a computable parent for each non-root state can suffice for an enumeration \cite{r4}.

The base polytope is the convex hull of the basis indicator vectors. Its edges are exactly the exchanges \cite{r45}. Higher-dimensional faces carry compatibility information absent from an individual exchange. Lovász's homology theory for spanning trees illustrates a different way of going beyond the one-skeleton \cite{r70}. Neither construction says that an arbitrary cycle of exchanges bounds a face.

Whitney's theorem concerns a different choice of states \cite{r112}. Now the states are graph representations of a graphic matroid, not bases of one representation. A Whitney twist interchanges the two attachments on one side of a two-vertex separation. Together with identification of vertices in distinct components and the inverse cleaving operation, such moves relate representations with isomorphic cycle matroids (disregarding isolated vertices). Unrestricted vertex identification would be wrong: identifying the ends of a path in one component can create a circuit.

\section{Whitehead moves on trivalent graphs}
Let $GG(n)$ have as vertices the isomorphism classes of connected cubic multigraphs of even order $n$; a loop contributes two to the degree. Contract a non-loop edge $uv$. Its four remaining incident half-edges were paired $ab\mid cd$ at the endpoints. Split the resulting vertex according to $ac\mid bd$ or $ad\mid bc$ and insert a new joining edge. This preserves connectedness and cubic degree but can create a loop or parallel edge. The two alternatives need not yield distinct isomorphism classes.

\subsection{An exact small example}
Table~\ref{tab:cubic} specifies the entire underlying simple graph $GG(6)$, rather than a selection of representative drawings. The first two rows are $K_{3,3}$ and the triangular prism. Removing loops and parallel edges \emph{from the state graph} does not remove cubic multigraphs \emph{from its vertex set}.
\begin{table}[htbp]\centering\small
\caption{The 17 vertices and 25 unordered adjacencies of $GG(6)$. In a representative, $ij$ denotes one edge and repetitions are significant. Each adjacency is printed only at its smaller endpoint.}\label{tab:cubic}
\begin{tabular}{rll}\toprule State & Representative edge multiset & Higher-numbered neighbours\\\midrule
1 & \texttt{12 13 14 25 26 35 36 45 46} & 2 \\
2 & \texttt{12 13 14 23 25 36 45 46 56} & 3 \\
3 & \texttt{12 12 13 24 35 36 45 46 56} & 4, 5, 6 \\
4 & \texttt{11 12 23 24 35 36 45 46 56} & 7, 8 \\
5 & \texttt{12 12 13 24 34 35 46 56 56} & 7, 9 \\
6 & \texttt{12 12 13 24 35 35 46 46 56} & 8 \\
7 & \texttt{11 12 23 24 34 35 46 56 56} & 8, 10, 11 \\
8 & \texttt{11 12 23 24 35 35 46 46 56} & 12 \\
9 & \texttt{12 12 13 23 34 45 46 56 56} & 10 \\
10 & \texttt{11 12 23 23 34 45 46 56 56} & 13, 14 \\
11 & \texttt{11 12 23 24 34 35 45 56 66} & 12, 14 \\
12 & \texttt{11 12 23 24 35 35 45 46 66} & 13, 15 \\
13 & \texttt{11 12 23 24 33 45 46 56 56} & 16 \\
14 & \texttt{11 12 23 23 34 45 45 56 66} & 16 \\
15 & \texttt{11 12 23 24 34 35 46 55 66} & 16 \\
16 & \texttt{11 12 23 23 34 45 46 55 66} & 17 \\
17 & \texttt{11 12 23 24 33 45 46 55 66} &  \\
\bottomrule\end{tabular}\end{table}

To reproduce the table, start at $K_{3,3}$. For each non-loop edge retain it as the joining edge and exchange one of the two other half-edges at each endpoint. Canonicalise each new multiset by taking its lexicographically smallest sorted list over the $6!$ vertex permutations. Enqueue unseen representatives until the queue empties; discard self-transitions and merge repeated unordered pairs. Connectivity of the unrestricted Whitehead graph makes this traversal exhaustive. Retaining all four half-edge exchange choices double-counts the two alternative pairings; this is harmless for the simple adjacency table but not for a move-counting chain.

\subsection{Scale, restrictions and bottlenecks}
The diameter for single moves is $\Theta(n\log n)$; if commuting moves may be made simultaneously for unit cost, the corresponding order is logarithmic \cite{r87,r86}. The ordinary degree bound $O(n)$ does not by itself prove the sharp single-move lower bound: comparing $(Cn)^r$ to $\exp(\Theta(n\log n))$ gives only $r=\Omega(n)$. Markings, fixed legs and restrictions to simple graphs must be specified when importing a diameter theorem.

Girth provides another restriction. Count loops as cycles of length one and pairs of parallel edges as cycles of length two. Rafi's project account distinguishes the connected simple and nonsimple strata from higher-girth subspaces \cite{r86}. When every three-edge path lies on a shortest cycle, the local shortening mechanism described there can make a state isolated under a girth constraint. Connectedness of the full space alone says nothing about whether a path can avoid temporary deterioration.

Grave de Peralta and Kolpakov prove that the outer conductance of their directed Whitehead move graph tends to zero \cite{r34}. A bridge explains the bottleneck: a move away from it leaves the separation intact. Normalising the number of outward arcs by outgoing volume is not the same as normalising by the number of states, since degrees grow with $n$. The conclusion should not be transferred to a different quotient walk without comparing the two kernels.

\section{A graph of all trees of fixed order}
Enyioha and collaborators study local transfers in trees \cite{r39}. If $uv,uw$ are edges and $v\ne w$, replace $uw$ by $vw$. The component hanging through $w$ moves as a unit. This move is a spanning-tree exchange in the complete host, but not every spanning-tree exchange is such a slide. In a path $1$--$2$--$3$--$4$, replacing $12$ by $14$ is a single unrestricted exchange; sliding the attachment of vertex 1 from 2 to 4 takes two steps.

Fix a labelled centre $r$. Unless the tree is a star at $r$, some neighbour $u$ of $r$ has a neighbour $w\ne r$ farther from $r$. Transfer $uw$ to $rw$. The degree of $r$ increases by one, so a star is reached in $n-1-\deg_T(r)$ moves. This count is exact because one transfer changes that degree by at most one. Reversing transfers gives connectivity. In the unlabelled quotient the distance to the star is $n-1-\max_v\deg_T(v)$, illustrating how a change in identity can turn a prescribed target into a choice of targets.

\section{Triangulations, pseudotriangulations and flips}
In a straight-line triangulation of a planar point set, an interior edge can be flipped precisely when its two incident triangles form a convex quadrilateral. In that case the other diagonal gives the unique replacement. Lawson established connectivity for planar point sets in general position \cite{r68}. For a convex $n$-gon every interior edge is flippable. The flip graph is the one-skeleton of the associahedron of dimension $n-3$; its diameter is $2n-10$ for $n\ge13$ \cite{r98,r83}. This expression is not an upper bound for all small polygons. Through the dual rooted binary tree a diagonal flip becomes a tree rotation.

An exact diameter for a family does not give an algorithm for the distance of two specified members. The decision problem for flip distance in a simple polygon is NP-complete \cite{r1}; results for general planar point sets likewise give hardness \cite{r71,r82}. These are not proofs of hardness for the convex polygon. Pseudotriangulations, whose faces have three convex corners but may have reflex chains between them, require their own feasibility and flip conventions \cite{r91}.

In higher dimensions a circuit supports a geometric bistellar flip. Regular triangulations arise by projecting the lower faces of a lifted configuration. They are vertices of the secondary polytope, whose edges encode flips between adjacent regular triangulations \cite{r46,r33}. Its skeleton supplies connected paths between regular triangulations. This does not force the full flip graph to be connected: Santos constructed a disconnected example in dimension six \cite{r95}. Geometric flips on a fixed configuration are not Pachner moves on abstract triangulations. The latter can change the vertex set; for closed PL manifolds, bistellar equivalence characterises PL homeomorphism \cite{r81}.

Carr and Devadoss' graph-associahedron starts with a connected graph $H$ \cite{r19}. A tube is a nonempty proper connected induced vertex set. Two tubes are compatible if nested, or disjoint with no edge between them. A vertex of the polytope is a maximal compatible collection; an edge exchanges one tube. Paths, cycles and complete graphs as hosts yield associahedra, cyclohedra and permutohedra respectively. Here a state is a family of subgraphs, not a single triangulation of the host.

\section{Degree sequences and switch graphs}
Fix a graphical degree vector indexed by labelled vertices. A 2-switch replaces disjoint edges $ab,cd$ by $ad,bc$, provided the new edges are absent. The four degrees are unchanged. The graph of simple realisations with this move is connected \cite{r105}. One way to understand the proof is to colour the edges of the symmetric difference of two realisations by their origin. Red and blue degrees balance at each vertex, permitting alternating closed trails. An actual switch sequence must still avoid occupied chords and repeated endpoints; an alternating trail is not automatically one legal switch.

Connectivity establishes reachability, not uniform sampling or rapid mixing. Proposing a symmetric random switch and retaining the current state after an invalid proposal differs from uniformly choosing a distinct legal neighbour. A holding probability can enforce aperiodicity. Rapid-mixing results concern specified families and specified kernels \cite{r27,r41,r49}; an invariant degree vector alone supplies no mixing bound.

Seidel switching at a vertex subset toggles all adjacencies across its cut and preserves all adjacencies within either side \cite{r97}. A triple meeting the cut has two incident cross-pairs, so the parity of its edge count is invariant. This move can change many degrees. A local complementation instead toggles adjacency among the neighbours of a single vertex \cite{r14}. The word `switch' is therefore insufficient to identify either an invariant or a state graph.

\section{Reconfiguration graphs}
Fix an instance and take its feasible solutions as states. Reachability, shortest transformation and unconstrained existence of a solution are different computational questions \cite{r57,r78,r108,r15}. An implicit graph may have exponentially many states even when one state has a short description and neighbours are easy to generate.

\paragraph{Proper colourings.} A vertex of $R_k(H)$ assigns one of $k$ named colours to each vertex of $H$, properly. One move recolours a single vertex. On a $d$-degenerate graph, $k\ge d+2$ ensures connectivity \cite{r21}. Remove a vertex of degree at most $d$, reconfigure the rest by induction, and recolour the removed vertex out of the way before any conflicting step. There is a spare colour because at most $d$ neighbour colours and the incoming colour are forbidden. This argument does \emph{not} prove a quadratic diameter. Bousquet and Heinrich give an $O_d(n^{d+1})$ bound in this range; the general quadratic bound is Cereceda's conjecture \cite{bh}. With $d+1$ colours the clique $K_{d+1}$ is frozen. For unrestricted host graphs, three-colour reachability is polynomial-time decidable, whereas for each fixed $k\ge4$ reachability is PSPACE-complete \cite{r22,r12}. This concerns arbitrary inputs, not the above palette guarantee.

A Kempe change interchanges two colours on one connected component induced by their colour classes. On a complete graph it can exchange two colours although every single-vertex recolouring is forbidden. For connected noncomplete $k$-regular graphs, $k\ge3$, all proper $k$-colourings are Kempe equivalent except in the cubic triangular prism \cite{r11}. The exception is not $K_{3,3}$.

\paragraph{Tokens and subgraphs.} Independent sets of fixed size support token sliding along an edge or token jumping to any vacant site, subject to continued independence. On an edgeless host no token can slide, but every two sets of the same size are connected by jumps. Token addition/removal allows intermediate sizes above a specified lower bound, so it does \emph{not} use exactly the same state set. Parameterised results depend on both the host class and the rule \cite{r15}. The symmetric difference of two perfect matchings is a disjoint union of alternating even cycles. Flipping entire alternating cycles connects them immediately; restricting to facial cycles or cycles of length four is a different problem. For shortest paths, a move can replace a single internal vertex while preserving the endpoints and length. Local feasibility need not imply a short route to another feasible solution.

\section{Orientations and distributive lattices}
An $\alpha$-orientation of a fixed plane graph prescribes the outdegree $\alpha(v)$ at every vertex. The difference of two feasible orientations is a circulation on the edges where they disagree; reversing a directed cycle preserves the outdegrees. Fix an outer face. Felsner's order on feasible orientations is a distributive lattice \cite{r42}; Propp develops a related orientation framework \cite{r85}. A subtlety concerns the cover moves. Rigid edges, those oriented alike in all feasible orientations, never flip. After deleting rigid edges one uses the appropriate essential face boundaries; they need not have been single faces in the original embedding. Nor does an infeasible prescription produce a lattice of solutions.

The face-potential description explains the order: relative to a reference orientation, a circulation can be encoded by differences of integer potentials on neighbouring faces, normalised at the outer face. A permitted elementary reversal changes one face potential by one. This viewpoint underlies height-function methods for planar tilings \cite{r106}. Bijections can transport the lattice to other combinatorial families, but they transport the \emph{specified} covers. In particular, the full basis-exchange graph of spanning trees is not generally a lattice cover graph: the three spanning trees of a triangle have exchange graph $K_3$, while a cover graph cannot contain a triangle.

\section{Graph rewriting and graph edit distance}
A graph grammar supplies rules rather than listing states. In double-pushout rewriting a rule is a span $L\leftarrow K\rightarrow R$. A match of $L$ finds what may change, $K$ specifies what survives, and $R$ specifies the replacement. A pushout complement removes the old part; a pushout glues in the new part \cite{r37,r92}. In the usual injective setting the dangling condition forbids deleting a vertex while retaining an incident edge outside the match. Two embeddings of the same left-hand side may define different derivations with isomorphic targets.

The derivation graph from an initial graph contains the reachable graphs and their one-step rewrites. Termination excludes infinite forward paths; confluence requires any two descendants of the same state to admit a common descendant. One diamond illustrates a joinable peak but does not prove confluence. A terminating confluent system has unique normal forms up to the chosen identity. Mere existence of a route to a normal form does not imply termination of every route.

For edits of attributed graphs, assign a nonnegative cost to each operation and take the infimum of path costs \cite{r94,r18,r44}. Concatenation gives the triangle inequality. Symmetric inverse edits give symmetry; to obtain a finite metric on isomorphism classes one also needs connectivity and separation of distinct classes. A positive uniform lower bound on nontrivial edits suffices for separation. Zero-cost relabellings may intentionally identify states. Ordered labelled tree edit distance admits dynamic programming under the classical edit operations \cite{r116,r8}; the algorithm does not extend simply by dropping the sibling order.

\section{Distributed graphs and two-level transformation}
Taentzer represents a distributed graph by a network diagram of local graphs and structure morphisms \cite{r104}. For a fixed index category $I$, a diagram $F:I\to\mathsf{Graph}$ assigns a local graph to each site and a graph morphism to each interface arrow, compatibly with composition. An interface arrow describes how pieces of one object fit together; it is not a temporal transition from one site to another.

A distributed rewrite changes the entire diagram. For fixed shape, colimits in a functor category are computed pointwise when they exist in the target category. When the network shape can itself change, a merely componentwise calculation does not settle the gluing problem. Taentzer's distributed gluing conditions explain when local updates assemble into a legal global derivation. The distinction is visible even without category theory: two sites sharing a vertex cannot independently delete it and retain an edge incident with it. In the resulting derivation graph the outer vertices are whole diagrams, not sites. Thus one object can have an internal graph of graphs and itself be a state in a second graph of graphs.

\section{Phylogenetic tree spaces}
Fix a set of named leaves and consider unrooted binary trees, with internal vertices unlabelled. Each internal edge separates four incident subtrees into two pairs. Nearest-neighbour interchange (NNI) replaces this pairing by either alternative. Subtree prune-and-regraft (SPR) detaches a subtree and reattaches it elsewhere; tree bisection and reconnection (TBR) also allows the attachment site on the detached side to change. Suppressing degree-two vertices as necessary gives $d_{\rm TBR}\le d_{\rm SPR}\le d_{\rm NNI}$ on this common state family \cite{r2,r90}. For $n$ labelled leaves the NNI diameter is $\Theta(n\log n)$ \cite{r69}. Computing exact NNI distance is NP-hard \cite{r30}; NP-completeness is a property of the decision version with a distance threshold, not of the numerical distance itself.

Ranked NNI uses rooted trees with an order on internal events. Admissible interchanges respect adjacent ranks and rank swaps are additional moves. Its shortest paths can be computed in polynomial time \cite{r25}. This comparison changes both the data in a state and the move repertoire: ranks alone do not explain the complexity difference.

Billera--Holmes--Vogtmann (BHV) space retains edge lengths \cite{r9}. For unrooted binary trees with $n\ge4$ labelled leaves and pendant lengths omitted, each topology indexes an orthant $\R_{\ge0}^{n-3}$. A zero coordinate contracts its edge; faces with the same unresolved topology are glued. Two distinct maximal orthants share a facet exactly when their topologies are NNI neighbours. Each degree-four unresolved vertex admits three resolutions, so more than two orthants can meet at one facet. The analogous rooted convention has $n-2$ internal lengths for $n$ leaves. BHV space is CAT(0), hence has a unique geodesic between two metric trees; this geodesic can pass through a lower-dimensional face. Owen and Provan compute it in polynomial time \cite{r80}. Tropical tree space gives a related fan description \cite{r100}, not an identification of the BHV metric with an NNI move count.

\section{Dynamic network topologies}
Mesbahi studies graphs whose topology depends on a continuous system state \cite{r74,r75}. Write $q:X\to\Omega$ for the map assigning a graph to a physical configuration. A proximity rule, for instance, joins two agents when their separation is below a threshold. The fibres $q^{-1}(G)$ are regions, possibly disconnected. A trajectory $x(t)$ induces a graph-valued signal $q(x(t))$; crossing a threshold changes the graph but says nothing by itself about whether agents converge to consensus \cite{r60,r79}.

Three notions of adjacency matter: two regions can touch geometrically, one can be entered from the other by an admissible trajectory, or two snapshots can follow one another in sampled data. These relations can disagree. A coarse path may concatenate crossings that require incompatible physical states in the common region. A Markov assumption on observed topologies therefore requires justification. Temporal networks record event order or activation intervals \cite{r55}; their time-respecting paths run between agents and should not be confused with paths between whole topologies.

Abstract graph metrics dispense with the physical dynamics. An edge rotation changes $uv$ to $uw$, retaining $u$ and requiring $uw$ absent. It preserves edge count, but not the degree vector \cite{r23,r6,r113}. The local tree slide above further requires the two attachment sites to be adjacent in the retained tree. A shortest abstract rotation sequence need not be implementable by a controlled physical system.

\section{Triangle--star exchanges and the Petersen family}
A $\Delta Y$ exchange removes the three edges of a triangle and inserts a new vertex joined to its corners. Its simple-graph inverse requires a degree-three vertex with distinct, pairwise nonadjacent neighbours. Both preserve edge count but change the number of vertices. Starting at $K_6$, the exchanges generate the seven isomorphism classes of the Petersen family. The significance is not simply that the state graph is small: a graph admits a linkless embedding in three-space exactly when none of these seven graphs is a minor \cite{r93,r89}. Generation by exchanges and obstruction by minors use two different edge relations.

Conway and Gordon proved parity statements forcing a nontrivial link in embeddings of $K_6$ and a knotted Hamiltonian cycle in embeddings of $K_7$ \cite{r26}. Hashimoto and Nikkuni obtain integral identities for Petersen-family graphs \cite{r51}. Direction matters when transporting a spatial invariant through a local exchange: preservation in the forward direction is not automatically preservation in reverse. The larger family generated from $K_7$ by both directions must not be identified with the subfamily generated by triangle-to-star moves alone.

In an electrical network the same drawing can represent a change of circuit with suitably transformed resistances \cite{r63}; it preserves terminal response, not a combinatorial degree sequence. Plane two-terminal reductions combine star--triangle moves with other reductions \cite{r40,r107}. Existence of a reduction strategy is not a termination theorem for the symmetric move system: as long as a move and its inverse are available one can alternate indefinitely.
\clearpage
\section{Filling-in sequences of pairwise comparisons}\label{sec:comparison}
A decision maker may be willing to compare three pairs today and several more tomorrow. The best set of four questions is of little use at the second sitting if it omits a question already answered. This is why the object to optimise is sometimes a path rather than a graph. The vertices along the path record which pairs have been compared; the numerical answers enter the assessment of those vertices, not their adjacency.

\subsection{What a vertex records}
For $n$ alternatives a positive reciprocal judgement satisfies $a_{ji}=a_{ij}^{-1}$, with $a_{ii}=1$. Record an undirected edge $ij$ when that pair has been elicited. In the noise-free ratio model $a_{ij}=w_i/w_j$; inconsistent observations need not admit such a representation. Choose an arbitrary orientation for each observed edge, put $b_{ij}=\log a_{ij}$, and let $B$ have row $e_i^\top-e_j^\top$ for that orientation. The incomplete logarithmic least-squares method (LLSM) solves
\[
 \min_{\one^\top y=0}\|By-b\|_2^2,\qquad
 L\widehat y=B^\top b,\quad L=B^\top B,\qquad
 \widehat w_i=\frac{\exp(\widehat y_i)}{\sum_j\exp(\widehat y_j)}.
\]
Reversing an orientation negates both its row and its observation and leaves the fit unchanged. Since $\ker L$ consists of vectors constant on connected components, one global normalisation identifies the weights exactly when the graph is connected \cite{r16}. On a tree the $n-1$ answers determine all log-weight differences without residual error. This is an identifiability statement, not a guarantee of accuracy: an erroneous judgement on a bridge influences every inferred ratio across that cut. Additional comparisons around a cycle permit a consistency check. The spanning-tree interpretation of LLSM relates these two regimes \cite{r72,r17}.

Write $\mathcal C_{n,m}$ for connected simple graphs with $n$ vertices and $m$ edges up to isomorphism. The comparison state graph $H_n$ consists of the layers $\mathcal C_{n,m}$ for $n-1\le m\le N=\binom n2$. There is an arc $[G]\to[H]$ if representatives differ by the addition of one missing edge. Connectedness is preserved under additions, so any proper spanning-subgraph inclusion factors into such steps. The arcs are therefore precisely the covers of the spanning-subgraph order on these classes. For a fixed representative $G$, its automorphism group acts on missing edges. Edges in one orbit give isomorphic extensions, but different orbits need not yield different target classes. Counting possible questions and counting possible next designs are therefore distinct operations. The bottom layer consists of trees, the top layer only of $K_n$. A path starts at a completed connected initial design; it does not prescribe the order of questions \emph{within} that initial tree.

\newpage
\subsection{Which paths are worth following?}
Szádoczki and Bozóki \cite{r101} evaluated every connected unlabelled pattern for up to six alternatives and each feasible budget. They compared the weights estimated from the observed subset with the weights obtained from the same complete matrix, using cardinal and ordinal measures, including Euclidean distance and Kendall's rank correlation. The reference is a complete-data estimate, not an independently known true preference vector. In their simulations the star performed best among trees, while regular or nearly regular patterns often performed well at higher budgets. The tree result itself cautions against treating balanced degrees as a universal law: for $n>3$ the star is the least balanced tree. Static pattern recommendations are discussed in \cite{r103,r102}. A subsequent six-colour experiment using 301 individual comparison matrices found the same recommended sequence of near-optimal patterns \cite{experiment}; it supplies empirical evidence from a different source, not a distribution-free theorem.

For a specified data-generating law and loss $\ell$, let $R_m(G)=\mathbb E\,\ell(\widehat w_G,\widehat w_{K_n})$. To attach this risk to an unlabelled vertex, the law and loss must be invariant under simultaneous relabelling, or the analyst must specify how assignments of alternatives to vertices are averaged. If a particular pair is especially costly or informative, the labelled problem can have a different answer. Monte Carlo estimates can be compared on the same simulated matrices using paired differences; a very small observed gap should not be interpreted as an established strict ordering without assessing its uncertainty.

\begin{center}
\begin{tikzpicture}[x=2.6cm,y=0.78cm, every node/.style={font=\small},s/.style={draw,rounded corners,inner sep=3pt},arr/.style={-{Stealth[length=4pt]}}]
\node[s] (p) at (0,0.9) {$P_4$};\node[s] (s) at (0,-0.9) {$K_{1,3}$};
\node[s] (c) at (1,0.9) {$C_4$};\node[s] (a) at (1,-0.9) {paw};
\node[s] (d) at (2,0) {$K_4-e$};\node[s] (k) at (3,0) {$K_4$};
\foreach \u/\v in {p/c,p/a,s/a,c/d,a/d,d/k}{\draw[arr] (\u)--(\v);}
\foreach \i/\m in {0/3,1/4,2/5,3/6}{\node at (\i,-1.7) {$m=\m$};}
\end{tikzpicture}
\end{center}
The diagram gives all of $H_4$. The paw is a triangle with one pendant edge. From the star all three missing pairs give a paw; from the path, one gives the cycle and two give the paw. Thus neither the absence of a star-to-cycle arc nor the transition probabilities can be read from the layer sizes alone. If stopping weights $q_m\ge0$ are specified, a minimum cumulative-risk sequence is obtained by the recursion
\[
 F_m(H)=q_m R_m(H)+\min_{G\to H}\{F_{m-1}(G)+c(G,H)\},
 \qquad F_{n-1}(T)=q_{n-1}R_{n-1}(T).
\]
Here $c$ is a specified transition penalty (already weighted by the probability of reaching the transition if appropriate). Keeping a minimising predecessor recovers the schedule. Alternatively, retaining only layer minimisers and testing reachability decides whether \emph{every} prefix can be optimal. Neither procedure assumes that a full optimal chain exists.

\newpage
\subsection{An exact comparison with spectral design}
Under the separate linear model $b=By+\varepsilon$, with centred $y$, zero-mean errors and $\operatorname{Cov}(\varepsilon)=\sigma^2 I$, the connected-graph estimator is $\widehat y=L^+B^\top b$. Its covariance is $\sigma^2 L^+$, where $+$ denotes the Moore--Penrose inverse. The variance of $\widehat y_i-\widehat y_j$ is therefore $\sigma^2$ times the effective resistance $R_{ij}$. Three familiar design objectives follow \cite{bailey}:
\[
 \begin{array}{ll}
 A: &\min Kf(G),\qquad Kf(G)=\sum_{i<j}R_{ij}=n\tr L^+;\\
 D: &\max\prod_{k=2}^n\lambda_k(L)=n\tau(G);\\
 E: &\max\lambda_2(L).
 \end{array}
\]
Here $\tau(G)$ counts spanning trees. E-optimality controls the largest variance over \emph{all unit contrasts} orthogonal to $\one$, not necessarily the worst individual pair. On trees $R_{ij}$ equals path length. For four vertices the star has $Kf=9$ and the path $10$; in the next layer the cycle has $Kf=5$ and the paw $19/3$. For the latter, the three within-triangle resistances contribute $2$ and the pendant vertex contributes $1+5/3+5/3$. Thus the unique A-optima are incompatible already at the first transition. By contrast all trees tie for D-optimality at the tree budget, since each has precisely one spanning tree. Even the \emph{sets} of optimisers for A and D differ at $n=4$. Spectral criteria illuminate the sequential obstruction, but they do not prove a ranking under the simulation loss or under heterogeneous respondent noise.
An edge-addition formula makes the difference between these criteria operational. For a missing pair $ij$, let $u=e_i-e_j$. On $\one^\perp$ the updated information matrix is $L+uu^\top$. The determinant lemma and the rank-one inverse formula give, respectively,
\[
 \frac{\tau(G+ij)}{\tau(G)}=1+u^\top L^+u,
 \qquad
 \tr L^+-\tr (L+uu^\top)^+=\frac{\|L^+u\|^2}{1+u^\top L^+u}.
\]
Thus the best next question for D-optimality is one of maximum effective resistance. For A-optimality, effective resistance alone is not the score: the numerator measures how strongly the new observation informs contrasts throughout the network. Neither one-step rule solves the path problem for an arbitrary distribution of stopping budgets. On the four-vertex star, for example, all missing pairs tie by symmetry; no choice among them repairs the incompatibility with the optimal next layer.

\section{Multilayer and interdependent networks}
A layer can denote a transport mode, a type of social relation or a time slice. A multilayer network specifies node--layer tuples and both intralayer and interlayer edges \cite{r64,r10}. Switching from a railway station to a bus stop is a move by a traveller inside this network; it does not turn the railway network into a bus network. Interdependence instead describes how service at one site depends on the functioning of another \cite{r43}. A cascade produces a sequence of surviving networks. Only at this latter level, after a failure rule has been specified, is a path a transformation sequence. Aggregating layers before computing connectivity can introduce paths that violate transfer or timing constraints.

\section{Hierarchical graph-of-graphs models}
Let $H=(I,F)$ be a graph on entities and attach an observed graph $G_i$ to each $i\in I$. In GoGNN, message passing within $G_i$ and pooling produce an entity vector; message passing on $H$ then uses relations between entities \cite{r111}. In interaction prediction the outer edge is a relation to predict, not a rewrite of one molecule into another. A test edge must not also be supplied as an observed input relation. Invariance of inner pooling under vertex permutations and equivariance under relabelling of entities are separate requirements.

PGON studies the distinguishing power of representations for structured entities \cite{r110}. Expressivity concerns the ability to separate inputs, not predictive accuracy on noisy observations. If two inner graphs have identical embeddings, the outer layer may still distinguish their contexts; it cannot reconstruct the lost internal distinction from the embeddings alone. GraphBHR learns or revises outer relations for imbalanced classification \cite{r20}. Within an iteration these edges relate examples. Across iterations a sequence of changes to the outer adjacency can itself be studied as a trajectory, provided an elementary update is specified.

De Iorio and coauthors infer a partition of variables into supernodes and a graphical dependence structure between them \cite{r32}. Neither the groups nor the superedges are assumed observed. A posterior sampler can move between candidate partitions and graphs; its proposal edges are not superedges of the model it estimates. Thus a single analysis can contain three distinct graphs: a variable-level dependence graph, a supernode graph and a computational state graph.

\section{Further models across disciplines}
Iterating a graph operator, such as taking the line graph, gives a directed graph with one successor per state \cite{r84}. In contrast, minor operations give many successors. Their transitive closure is the minor order \cite{r88}, but the elementary-operation graph need not be its Hasse diagram: deletion of a non-isolated vertex can factor through deletion of an incident edge. Local complementation gives a reversible equivalence; allowing vertex deletion as well gives vertex-minor reachability \cite{r14,r109}. Forest collapses of marked graphs give the spine of Outer space \cite{r28}. Forgetting the marking changes the quotient, not just the notation.

Reidemeister moves on knot diagrams preserve knot type; the unknot component admits a polynomial bound on the number of moves to the trivial diagram in terms of the starting crossing number \cite{r66}. This is not a finite diameter assertion for the unrestricted component. In chemistry, elementary rearrangements connect configurations, whereas interactions connect coexisting entities \cite{r5,r36}. Graph grammars can encode bond changes and distinguish matches that collapse to a common product class \cite{r3,r35}.

In network formation games, a directed move adds a mutually acceptable tie or removes a tie profitably for an endpoint. Sinks represent pairwise stability under the specified payoff convention; improving cycles obstruct global convergence \cite{r59,r58}. Actor-oriented models put transition rates on changes of ties \cite{r99}; a simulation chain for an exponential random graph instead targets a prescribed probability law \cite{r7}. Identical legal changes need not imply identical dynamics.

Community assembly graphs record transitions between viable sets of species under an invasion or loss rule \cite{r67}. A phenotype map partitions sequence space by structure; a fibre need not be connected by neutral mutations \cite{r96}. In spin systems single-site flips change magnetisation, while nearest-neighbour exchanges conserve it. The exchange move resembles token sliding, not unrestricted token jumping. In each example a conservation law is a candidate component invariant, not a proof of connectivity inside its level sets.

\section{What the state graph lets us compute}
Connectivity is often established by a constructive route to a canonical state. Exact distance requires more: a lower bound on every route that is attained by some route. Matroid exchange has both through the discrepancy from a target basis. A conductance estimate asks a different question: how much probability flow can cross a cut relative to the mass on its sides? Short diameter does not preclude poor conductance. Enumeration by reverse search can dispense with an explicit state graph if a parent map and child-generation test are available \cite{r4}.

Breadth-first search gives unit-cost distances; nonnegative costs admit Dijkstra's algorithm. In a layered acyclic graph, dynamic programming needs just one pass in topological order. These complexity statements are in terms of the state graph, which can be exponentially larger than a description of a single state. Higher cells can record commuting moves or degenerations; a four-cycle alone is not evidence of commutation without a rule specifying its filling.

\section{Modelling cautions}
State explicitly what is fixed, including labels, embedding, allowed multiplicities, and intermediate feasibility. State whether the edges are symmetric and whether repeated moves to the same target are counted. If discussing probabilities, specify the proposal, rejection rule and target measure. If passing to a quotient, check path lifting for reachability, lumpability for stochastic evolution and invariance for costs. These tests are different: an unlabelled path can be implementable although its risk depends on the chosen labelling.

\section{Glossary}
\begin{description}
\item[State / host.] A state is one feasible object; a host is fixed data shared by many states.
\item[Move / match.] A move is an allowed change; a match locates a particular application of its rule.
\item[Orbit / fibre.] An orbit identifies states related by symmetries; a fibre identifies states with the same observed value, not necessarily related by symmetry.
\item[Cover / reachability.] A cover has no intermediate comparable element. Reachability allows a sequence of elementary steps.
\item[Conductance / diameter.] Conductance measures escape across cuts for a specified walk; diameter measures a worst shortest path.
\item[Outer edge.] Depending on the construction, a transition, a relation between structured entities, or an inferred dependence between groups.
\end{description}

\end{document}